\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,needspace}
\usepackage[letterpaper,hmargin=1.06in,top=.87in,bottom=.85in]{geometry}
\usepackage{xcolor}
\IfFileExists{twemojis.sty}{\usepackage{twemojis}}{%
  \usepackage{graphicx}
  \newcommand{\texttwemoji}[1]{\raisebox{-.1ex}{%
    \includegraphics[height=1.1\fontcharht\font`X]{figures/twemoji-bear.pdf}}}}
\usepackage{accsupp}
\makeatletter
\DeclareUnicodeCharacter{1F43B}{%
  \begingroup
  \let\Gread@transgrouptrue\Gread@transgroupfalse
  \BeginAccSupp{space,method=hex,unicode,ActualText=D83DDC3B}\EndAccSupp{}%
  \texttwemoji{bear}\endgroup}
\makeatother
\definecolor{linkblue}{HTML}{17568A}
\usepackage[colorlinks=true,allcolors=linkblue]{hyperref}
\hypersetup{pdfauthor={twinheterodox},pdftitle={Linear independence of Möbius digit sums},
  pdfsubject={Values of multiplicative generating functions at reciprocal powers of Pisot numbers},
  pdfinfo={IllustrationCredit={Bear glyph from Twemoji by Twitter, Inc. and other contributors
    (https://github.com/twitter/twemoji), licensed under CC BY 4.0
    (https://creativecommons.org/licenses/by/4.0/).}}}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\OK}{\mathcal O_K}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{\Large\bfseries Linear independence of Möbius digit sums}
\author{twinheterodox\\[-1pt]{\small Prepared with Codex}}
\date{December 6, 2026}

\begin{document}
\maketitle
\begin{abstract}
Partition the squarefree positive integers by the parity of their number
of prime factors. We prove that the two sums of \(2^{-n}\) over these sets,
together with \(1\), are linearly independent over \(\Q\). Thus subtracting
any rational multiple of one from the other gives an irrational number.
At every Pisot base \(\beta\), independence holds over \(\Q(\beta)\)
simultaneously for all reduced classes of a fixed modulus and all dilations
\(n\mapsto rn\), \(r\ge1\) an integer. For multiplicative functions whose
values on prime powers depend only on the exponent and lie in
\(\{-1,0,1\}\), with both a zero and a nonzero value, we characterize the
nonvanishing classes and prove joint independence of their series values.
\end{abstract}

\section{Two binary numbers}

At each squarefree positive integer \(n\), place a \(1\) in the \(n\)th
binary place of one of two numbers. Use the first number if \(n\) has an
even number of prime factors and the second if it has an odd number.
At all other places put zeros. In terms of the Möbius function \(\mu\),
which takes the values \(+1\) and \(-1\) on these two sets and \(0\)
off them, the numbers are
\[
 P=\sum_{\mu(n)=1}2^{-n}=2^{-1}+2^{-6}+2^{-10}+\cdots,\qquad
 N=\sum_{\mu(n)=-1}2^{-n}=2^{-2}+2^{-3}+2^{-5}+\cdots .
\]
The first place belongs to \(P\) because \(1\) has no prime factors.
The Chinese remainder theorem gives arbitrarily long blocks of consecutive
integers each divisible by a different prescribed prime square. Both
expansions have zeros throughout these blocks and infinitely many ones,
at primes for \(N\) and at twice an odd prime for \(P\). Neither expansion
is eventually periodic, so both numbers are irrational. Their ones occupy
disjoint positions, so \(P+N\) has a \(1\) at exactly the squarefree positions.
The same zero blocks and the ones at primes prove \(P+N\) irrational too.
Could \(P-N\) or \(P-2N\) be rational? We prove that \(P-tN\) is
irrational for every \(t\in\Q\).

We can replace \(2^{-n}\) by \(\beta^{-n}\) for any \emph{Pisot number}
\(\beta\), a real algebraic integer greater than \(1\) whose other conjugates
all have absolute value less than \(1\)~\cite[\S2.3]{fp}.

\begin{theorem}[Möbius signs]\label{thm:signs}
The numbers \(1,P,N\) are linearly independent over \(\Q\).
More generally, fix a Pisot number \(\beta\) and a modulus \(m\ge1\).
For every reduced class \(a\bmod m\), each sign \(\varepsilon\in\{1,-1\}\)
and every positive integer \(r\), put
\[
 B_{\varepsilon,a,r}=\sum_{\substack{n\ge1,\ n\equiv a\bmod m\\
                                     \mu(n)=\varepsilon}}\beta^{-rn}.
\]
Then \(1\) and all the “Bear” numbers \(B_{\varepsilon,a,r}\) are jointly
linearly independent over \(\Q(\beta)\).\footnote{Every finite gathering of
Bears is linearly independent.~🐻}
\end{theorem}

\begin{samepage}
In particular, the difference
\[
             P-N=\sum_{n\ge1}\frac{\mu(n)}{2^n}
                 =0.102011334817810364743\ldots
\]
is irrational. Its decimal digits form OEIS sequence
\href{https://oeis.org/A238270}{A238270}~\cite{oeis}.
\end{samepage}

In the series \(B_{\varepsilon,a,r}\), \(n\) determines the residue class and \(r\)
moves the coefficient to position \(rn\).
For example, take \(m=4\) and \(\beta=2\). Sorting the odd squarefree
integers by both sign and residue \(1\) or \(3\) gives four binary
numbers. These four, their four counterparts with all digit positions
doubled, and \(1\) are linearly independent over \(\Q\).
Throughout, independence of an infinite family means independence of
each finite subfamily.

\paragraph{Why \(P-tN\) is irrational.}
In \(P-2N\) the first two terms cancel, since \(2^{-1}-2\cdot2^{-2}=0\).
To prevent cancellation for any fixed nonzero \(t\in\Q\), we isolate a
prime between two long blocks of zeros. Write \(S=P-tN=\sum_{n\ge1}c_n2^{-n}\).
Given \(L\ge1\), choose a different prime \(q_h>L\) for each offset
\(0<|h|\le L\). The congruences \(x\equiv-h\pmod{q_h^2}\) define a
reduced residue class by the Chinese remainder theorem, since \(q_h\nmid h\).
Dirichlet's theorem~\cite{dirichlet} gives a prime \(x>L\) in that class.
Then \(c_x=-t\), and each neighbor \(x+h\) has a square factor, so
\(c_{x+h}=0\).

If \(S\) were rational, the remainders
\(R_k=2^kS-\sum_{n=1}^k c_n2^{k-n}\) would have a common denominator,
since \(c_n\in\{0,1,-t\}\). The zeros before \(x\) make the remainder
small, and those after \(x\) keep it nonzero. Indeed,
\[
 R_{x-L-1}=2^{-L-1}(-t+E_L),\qquad
 E_L=\sum_{h>L}c_{x+h}2^{-h},\qquad |E_L|\le\max(1,|t|)\,2^{-L}.
\]
For large \(L\), \(|E_L|<|t|\), so these remainders are nonzero and tend
to zero, which is impossible with a common denominator. The digit argument
covers \(t=0\). Since \(N\) is irrational, a nontrivial rational relation
among \(1,P,N\) would have a nonzero coefficient of \(P\). Dividing by it
would give \(P-tN\in\Q\) for some rational \(t\), a contradiction.

\paragraph{Earlier results.}
Borwein and Coons~\cite[discussion preceding Corollary~2]{bc} used the prime-square
congruences above to prove that \(\sum_{n\ge1}\mu(n)3^{-n}\) is
irrational. They also proved that \(\sum_{n\ge1}\mu(n)z^n\) is
transcendental over \(\Q(z)\). Their zero blocks alone also suffice for
\(P-N\) at base two. In any such remainder, the absolute value of the first
nonzero term exceeds the sum of the absolute values of all later terms,
since some later coefficient vanishes.

There are also earlier results for the squarefree support itself.
Chen and Ruzsa~\cite{cr} proved irrationality of
\(\sum_{n\in A}n2^{-n}\) for every infinite set \(A\) of squarefree
integers. A second proof of the irrationality of \(P+N\) comes from the
identity \(\mu(n)^2=\sum_{d^2\mid n}\mu(d)\). At any integer \(b\ge2\),
\[
          \sum_{n\ge1}\frac{\mu(n)^2}{b^n}
              =\sum_{d\ge1}\frac{\mu(d)}{b^{d^2}-1}.
\]
The right-hand side is irrational by the sparse Lambert
criterion~\cite[Theorem~1]{lambert}, since infinitely many \(\mu(d)\)
are nonzero and \(\sum_d|\mu(d)|/d^2<\infty\). At \(b=2\) the left-hand
side is \(P+N\).

For comparison, Kudo's polynomial-exponent theorem~\cite[Theorem~1.1]{kudo}
already gives independence of \(1\) and the sums
\(\sum_{n\ge1}\beta^{-rn^2}\) as \(r\ge1\) varies. The criteria of
Kaneko, Suzuki and Tachiya~\cite[Theorems~1 and~2]{kst} allow more
general supports but require their density to tend to zero along a
sequence. The support of both \(\mu\) and \(\mu^2\) has density
\(\prod_p(1-p^{-2})=6/\pi^2\). The proof here uses the freedom to
prescribe prime factors at a few positions, even within a set of
positive density.

\section{Which residue classes contribute?}

The two functions \(\mu\) and \(\mu^2\) are multiplicative. Both vanish
on \(p^j\) for \(j\ge2\), and their respective values at \(p\) are
\(-1\) and \(1\), independently of the prime. Allow a common sequence
\(u=(u_1,u_2,\ldots)\) of prime-power values in \(\{-1,0,1\}\), and set
\[
        f_u(1)=1,\qquad f_u(n)=\prod_{p^j\parallel n}u_j\quad(n>1).
\]
Here \(p^j\parallel n\) means that \(p\) occurs in \(n\) to exact exponent
\(j\ge1\). Martin, Mossinghoff and Trudgian~\cite{mmt} studied these
functions, called \emph{fake mu's}, through the bias of their partial
sums. We consider their ordinary generating functions.

Throughout this section and the proof, \(u\) contains both a zero entry
and a nonzero entry. The former lets us annul a coefficient by fixing
one prime exponent, and the latter gives us integers \(n>1\) with
\(f_u(n)\ne0\). Let
\[
  g(u)=\gcd\{j\ge1:u_j\ne0\},\qquad U_m=(\Z/m\Z)^\times,\qquad
  U_m^g=\{v^g:v\in U_m\}.
\]
For \(m=1\) we take \(U_1\) to be the one-element group. For \(a\in U_m\)
write
\[
      G_{u,a}(z)=\sum_{\substack{n\ge1\\n\equiv a\bmod m}} f_u(n)z^n
             \qquad(|z|<1).
\]
For example, choose \(u_j=1\) for even \(j\) and \(u_j=0\) for odd \(j\).
Then \(f_u\) indicates the perfect squares. Modulo \(5\), the reduced
classes \(2\) and \(3\) give zero series, while \(1\) and \(4\) contain
squares. The next theorem determines the exact restriction for every \(u\).

\begin{theorem}[Prime-power values]\label{thm:general}
Fix a Pisot number \(\beta\) and an integer \(m\ge1\). For \(a\in U_m\),
the series \(G_{u,a}\) vanishes identically exactly when
\(a\notin U_m^{g(u)}\). The indexed family
\[
   1,\qquad G_{u,a}(\beta^{-r})\qquad
   \bigl(u\text{ as above},\ a\in U_m^{g(u)},\ r=1,2,\ldots\bigr)
\]
is linearly independent over \(\Q(\beta)\).
\end{theorem}

The restriction to reduced classes matters even for the squarefree
indicator. Every even squarefree number is twice an odd squarefree
number, so the even-class series at \(z\) equals the odd-class series
at \(z^2\). Fixing the modulus matters even among reduced classes.
At the same \(z\), the squarefree series for the odd class modulo \(2\)
is the sum of its series for the classes \(1\) and \(3\) modulo \(4\).

With \(m=1\) the theorem includes \(\mu\) together with the indicators
of the \(k\)-free integers for every \(k\ge2\). For the latter take
\(u_j=1\) for \(j<k\) and \(u_j=0\) for \(j\ge k\). In particular the
squarefree and cubefree sums are jointly independent with \(1\), although
every squarefree integer occurs in both.

\begin{proof}[Deduction of Theorem~\ref{thm:signs}]
Take \(u^-=(-1,0,0,\ldots)\) and \(u^+=(1,0,0,\ldots)\), giving
\(f_{u^-}=\mu\) and \(f_{u^+}=\mu^2\). Both have \(g(u)=1\).
For each \(a,r\), the two independent series in
Theorem~\ref{thm:general} give the signed difference and the sum
\[
 \begin{aligned}
   G_{u^-,a}(\beta^{-r})&=B_{1,a,r}-B_{-1,a,r},\\
   G_{u^+,a}(\beta^{-r})&=B_{1,a,r}+B_{-1,a,r}.
 \end{aligned}
\]
The change of coordinates is invertible for each pair, so it preserves
joint independence with \(1\). At \(\beta=2,\ m=1,\ r=1\) the two sign sums
are precisely \(P\) and \(N\). This proves both assertions.
\end{proof}

\section{An isolated coefficient at a Pisot base}\label{sec:tails}

Consider a linear combination of the two binary sign sums and the same
sums with their digit positions doubled. Choose an odd center \(x\), so
only the undilated sums can contribute there. To kill both dilations at
the left neighbor, make \(x-1\) and its half multiples of \(9\).
At the right neighbor, make \(x+1\) and its half multiples of \(25\).
This requires \(x\equiv1\pmod{18}\) and \(x\equiv-1\pmod{50}\), or
equivalently \(x\equiv199\pmod{450}\). The first two positive solutions
give opposite signs. The prime \(199\) has Möbius value \(-1\), and
\(649=11\cdot59\) has value \(+1\). Thus either undilated sign can be
isolated. We will construct such centers with arbitrarily many zeros on
each side.

The zeros after the center keep later
coefficients from cancelling its contribution. The zeros before it
make that nonzero contribution arbitrarily small after the preceding
terms have been removed. At an integer base, a rational value would
put all the rescaled remainders on a fixed rational grid. At a Pisot
base the same separation follows from the norm. We use the real
Pisot separation argument that Frougny and
Pelantová~\cite[Theorem~3.6]{fp} trace to Garsia~\cite{garsia}.

\begin{lemma}\label{lem:tails}
Let \(\beta\) be Pisot and \(K=\Q(\beta)\). Suppose \(c_j\), \(j\ge1\),
belong to a finite subset of \(K\). Assume there is a fixed
\(\delta\ne0\) such that for every \(L\ge1\) some \(x>L\) satisfies
\[
          c_x=\delta,\qquad c_{x+h}=0\quad(1\le |h|\le L).
\]
Then \(S=\sum_{j\ge1}c_j\beta^{-j}\) lies outside \(K\).
\end{lemma}

\begin{proof}
Suppose \(S\in K\). Multiply \(S\) and all \(c_j\) by the same positive
integer to make them algebraic integers, scaling \(\delta\) with them.
For \(k\ge0\) the rescaled remainder
\[
   T_k=\beta^kS-\sum_{j=1}^k c_j\beta^{k-j}
      =\sum_{i\ge1}c_{k+i}\beta^{-i}
\]
belongs to \(\OK\), the ring of integers of \(K\), by the first expression.
For each other embedding \(\sigma:K\hookrightarrow\mathbb C\),
the Pisot condition gives \(|\sigma(\beta)|<1\). Summing a geometric
series in the first expression gives
\[
   |\sigma(T_k)|\le |\sigma(S)|+
        \frac{\max_j|\sigma(c_j)|}{1-|\sigma(\beta)|}.
\]
If \(T_k\ne0\), its norm is a nonzero integer. The norm is \(T_k\)
times one factor for each other embedding, all bounded independently of
\(k\). Hence \(|T_k|\ge\eta\) for some fixed \(\eta>0\) whenever \(T_k\ne0\).
When \(K=\Q\), one may simply take \(\eta=1\).

Use the second expression for \(T_k\) at a center \(x\). With
\(C=\max_j|c_j|\), the right gap gives
\[
        \left|T_{x-1}-\frac{\delta}{\beta}\right|
                 \le \frac{C\,\beta^{-(L+1)}}{\beta-1}.
\]
Hence \(T_{x-1}\) is bounded and nonzero for large \(L\). By the left
gap \(T_{x-L-1}=\beta^{-L}T_{x-1}\). These nonzero remainders tend
to zero as \(L\) grows, contradicting the lower bound.
\end{proof}

\section{Prescribing the center and its neighbors}\label{sec:arithmetic}

We first determine where the center can lie. We will need to choose
its prime factors outside a finite set, so that other dilations cannot
enter at this position. For instance, suppose the allowed exponents are
\(2\) and \(3\). To reach a prescribed unit \(a\), choose distinct primes
\(p\equiv a^{-1}\) and \(q\equiv a\bmod m\). Then \(p^2q^3\equiv a\)
because \(3-2=1\). The same idea works with the gcd of any set of
allowed exponents.

\begin{lemma}\label{lem:class}
If \(f_u(n)\ne0\) and \(n\) represents a unit modulo \(m\), then
\(n\bmod m\in U_m^{g(u)}\). Conversely, for any \(a\in U_m^{g(u)}\)
and any finite set of primes, there exists an integer \(n_0\equiv a\bmod m\)
coprime to every prime in that set with \(f_u(n_0)\ne0\).
\end{lemma}

\begin{proof}
Each prime exponent in a supported \(n\) is divisible by \(g=g(u)\).
Thus \(n\) is a \(g\)th power, including \(n=1\). Conversely, write
\(a=v^g\) in \(U_m\). Choose finitely many allowed exponents \(j_i\)
whose gcd is \(g\), and integers \(h_i\) with \(\sum_i h_i j_i=g\).
Dirichlet's theorem on primes in arithmetic progressions~\cite{dirichlet} supplies
distinct primes \(p_i\equiv v^{h_i}\bmod m\) outside the forbidden set.
Negative \(h_i\) use the inverse of \(v\) in \(U_m\).
Then \(n_0=\prod_i p_i^{j_i}\) has residue \(v^g=a\) and
\(f_u(n_0)=\prod_i u_{j_i}\ne0\).
\end{proof}

\Needspace{2\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:general}]
Lemma~\ref{lem:class} proves the assertion about zero series. For
independence, take a nonempty finite collection of distinct admissible
triples \((r,u,a)\) and nonzero coefficients \(\lambda_{r,u,a}\in K\).
We must show that their combination cannot belong to \(K\), since any
constant term in a relation would put it there. Collect terms by their
position \(j=rn\). Absolute convergence gives
\begin{equation}\label{eq:digits}
  \sum_{r,u,a}\lambda_{r,u,a}G_{u,a}(\beta^{-r})
      =\sum_{j\ge1}c_j\beta^{-j},\qquad
  c_j=\sum_{\substack{r,u,a:\ r\mid j\\j/r\equiv a\bmod m}}
            \lambda_{r,u,a}f_u(j/r).
\end{equation}
The \(c_j\) take only finitely many values. To apply
Lemma~\ref{lem:tails} we construct a fixed \(c_x\ne0\) whose two gaps
can be made as long as desired.

\smallskip\noindent\emph{One dilation and one class.}
Let \(M\) be the least common multiple of the dilations, and choose a
dilation \(r_0\) minimal under divisibility among them. Fix one triple
\((r_0,u_*,a_0)\) in the combination. Lemma~\ref{lem:class} supplies
\(n_0\equiv a_0\bmod m\) coprime to \(mM\) with \(f_{u_*}(n_0)\ne0\).
If we multiply \(n_0\) by primes congruent to \(1\bmod m\) and coprime to
\(M\), the product \(n\) stays in the same class, and the only dilation
that can divide \(r_0 n\) is \(r_0\). Indeed, any such dilation divides
\(M\), so it must divide \(r_0\), and minimality applies. Only the
functions at the pair \((r_0,a_0)\) can now contribute at the center.

\smallskip\noindent\emph{Separating those functions.}
Write \(b_u=\lambda_{r_0,u,a_0} f_u(n_0)\) for the remaining weights,
discarding zero weights. In particular \(b_{u_*}\ne0\).
Multiplication by a fresh prime to exponent \(j\) multiplies each
weight by \(u_j\). We need a product of such operations whose weighted
sum is nonzero. For example, take two functions, each with weight \(1\).
Let their values on every prime square be \(1\) and \(-1\), respectively.
At \(7^2\equiv4\bmod5\) their contributions cancel. Multiplication
by \(31^2\) keeps the residue \(4\), and at \(7^2\cdot31^2\) both
functions contribute \(1\). Interpolation selects a product of prime
powers for any finite list of distinct sequences.

For each remaining \(w\ne u_*\), and also for the all-zero sequence
\(w=0\), choose a coordinate \(i(w)\) with \(w_{i(w)}\ne(u_*)_{i(w)}\).
The polynomial in these finitely many coordinates
\[
   H(X)=\prod_w
     \frac{X_{i(w)}-w_{i(w)}}{(u_*)_{i(w)}-w_{i(w)}}
\]
equals \(1\) at \(u_*\) and \(0\) at each of the other sequences.
Including the origin makes its constant term zero. Since
\(\sum_u b_uH(u)=b_{u_*}\ne0\), some nonconstant monomial in \(H\)
satisfies
\begin{equation}\label{eq:monomial}
           \delta=\sum_u b_u\,u_{j_1}\cdots u_{j_t}\ne0,\qquad t\ge1.
\end{equation}
Realize its first \(t-1\) factors using distinct primes
\(p_i\equiv1\bmod m\) coprime to \(mMn_0\), even when some \(j_i\) repeat.
Leave the last prime free so that we can prescribe the neighboring
positions. Set
\[
      D=n_0\prod_{i<t}p_i^{j_i},\qquad A=r_0D,\qquad e=j_t .
\]
For every prime \(\ell\equiv1\bmod\operatorname{lcm}(m,M)\) with
\(\ell\nmid D\), take \(x=A\ell^e\). All prime factors added to \(n_0\)
are fresh, the class of \(x/r_0\) is \(a_0\), and
\eqref{eq:digits}--\eqref{eq:monomial} give \(c_x=\delta\).

\smallskip\noindent\emph{Making the neighbors zero.}
Fix \(L\ge1\). For each offset \(h\) with \(1\le |h|\le L\) and each
distinct \(u\) in the \emph{whole} combination, choose an exponent
\(s\ge1\) with \(u_s=0\). We will impose one congruence on \(\ell\)
forcing a fresh prime \(q\) to occur in \(x+h\) to \emph{exactly}
exponent \(s\). Mere divisibility by \(q^s\) would allow an exponent
where \(u\) becomes nonzero again. For example, \(7\) and \(17\) are
both \(2\bmod5\), yet \(5\) occurs twice in \(7^2+1=50\) and only
once in \(17^2+1=290\).

Write \(F(T)=AT^e+h\). We use Schur's observation that infinitely many
primes divide the values of a nonconstant integer polynomial~\cite{schur}.
For this \(F\) the argument also gives a simple root modulo the new prime.
Let \(B\) be a positive multiple of all primes already used and all
prime divisors of \(eAmMh\). For an integer \(k\),
\[
           F(hBk)/h=1+A h^{e-1}(Bk)^e\equiv1\bmod B .
\]
Choose \(k\) so that the absolute value of this integer exceeds \(1\).
Any of its prime divisors \(q\) is fresh and gives a root of \(F\bmod q\).
The root is a unit since \(q\nmid Ah\), and the derivative \(eAT^{e-1}\)
is nonzero there. A simple root lifts uniquely at each step to a root
modulo \(q^s\). Of its \(q\) lifts modulo \(q^{s+1}\), exactly one
remains a root. Choose any other lift as the residue of \(\ell\).
It is a unit and gives \(v_q(A\ell^e+h)=s\).

The primes for the different pairs \((h,u)\) are distinct and avoid
\(mM\). The Chinese remainder theorem combines their prescriptions
with \(\ell\equiv1\bmod\operatorname{lcm}(m,M)\) into one reduced
residue class. Dirichlet's theorem supplies a prime \(\ell\) in it
large enough that \(\ell\nmid D\) and \(x>L\).
At position \(x+h\), any contributing dilation \(r\) divides \(M\).
The prime \(q\) assigned to \((h,u)\) therefore has the same exact
exponent \(s\) in \((x+h)/r\) as in \(x+h\). It kills that term of
\eqref{eq:digits} because \(f_u(q^s)=u_s=0\). This holds for every
term at every prescribed offset, while \(c_x=\delta\) still holds.
Lemma~\ref{lem:tails} puts the combination outside \(K\), as required.
\end{proof}

\section*{Verification}
Two AI collaborators checked the residue-class construction in the
December 6 proof notes, including the Bézout and interpolation arguments.
Independent AI audits of the six- and seven-page December 6 drafts
checked the proofs and exposition of both theorems and reproduced the
printed examples. The final audit also checked the remainder formula for
\(P-tN\) by exact arithmetic at three prime centers for six rational values of \(t\).
The source bundle includes the command
\texttt{python3 checks/check\_examples.py}, run from its top-level
directory. It checks the two binary expansions at their first nonzero
positions, the centers \(199\) and \(649\) and their neighbors for
dilations \(1\) and \(2\), and the examples modulo powers of \(5\).
For the displayed decimal it sums the first \(100\) terms exactly and
bounds the remaining absolute error by \(2^{-100}\).

\end{document}